\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,needspace}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{calculation}[theorem]{Calculation}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\hypersetup{pdftitle={A level-463 Hecke eigensystem and a proposed PSL(3,128)-extension of Q},
            pdfauthor={Joshua H. Bornstein}}
\title[The level-463 Hecke eigensystem]{A level-\(463\) Hecke eigensystem and a proposed \(\PSL_3(\F_{128})\)-extension of \(\Q\)}
\author{Joshua H. Bornstein}
\date{December 9, 2026. Working draft}
\subjclass[2020]{Primary 12F12. Secondary 11F75, 11F80, 11Y40}
\keywords{Inverse Galois problem, Hecke eigenclass, modular symbol, finite simple group}
\begin{document}
\begin{abstract}
We compute a mod-\(2\) Hecke eigensystem at level \(463\) with coefficient
field \(\mathbb F_{128}\). A degree-seven factor of one Hecke operator isolates
the eigensystem. Applying Shaska's attachment theorem, with its totally real
endoscopic inputs, gives a finite Galois extension of \(\mathbb Q\) with group
\(\mathrm{PSL}_3(\mathbb F_{128})\), unramified at finite primes outside
\(\{2,463\}\). The two computed cubics force Frobenius orders \(16\,513\)
and \(127\), which determine the image. For the degree-\(16\,513\)
point field we compute all coefficients of a choice of defining polynomial
modulo \(15\). A bounded search specifies an integer lift with the required
splitting field. Its integer coefficients remain unevaluated.
\end{abstract}
\maketitle

\section{The realization}
Write \(k=\F_{128}\), \(G=\PSL_3(k)\), and \(n=128^2+128+1=16\,513\).
Since \(\gcd(3,127)=1\), the natural maps
\(\SL_3(k)\to\PSL_3(k)\to\PGL_3(k)\) are isomorphisms. We use the natural
action on the \(n\) points of \(\PP^2(k)\).

\begin{theorem}[Using Shaska's attachment theorem]\label{thm:main}
Assume the attachment result of \cite[Theorem~4.7, PDF v1]{Shaska}
for the level-\(463\) eigenclass in Calculation~\ref{calc:hecke}.
There is a finite Galois extension \(K/\Q\), unramified at all finite
primes outside \(\{2,463\}\), with Galois group \(G\). In the fixed field
\(E\) of a point stabilizer, \(3\) is inert. Above \(5\) there are three
primes of residue degree one and \(130\) of residue degree \(127\).
\end{theorem}

Shaska used mod-\(2\) Hecke eigenclasses in Steinberg homology to realize
\(\PSL_3(\F_8)\) at levels \(157,223,271\) \cite{Shaska}. Here the same
construction yields a degree-seven coefficient field at level \(463\).
The arithmetic input is Shaska's application of Scholze's torsion-cohomology
theorem \cite{Scholze}. The finite calculation below isolates a particular
eigensystem and distinguishes its image from every proper subgroup of \(G\).
Bely\u{\i}'s construction realizes the group over a finite abelian
number field \cite[pp.~252--255]{Belyi}. In characteristic two,
Abhyankar's trinomial \(Y^{16513}+Y+T\) realizes it over \(k(T)\)
\cite[\S1]{Abhyankar}. The question here concerns the base field \(\Q\).
Historical priority over \(\Q\) remains open in this account.

\section{The Hecke eigensystem}\label{sec:hecke}
Set \(N=463\). Let \(\Gamma\) consist of the matrices \(g\in\SL_3(\Z)\)
with \(g_{31}=g_{32}=0\bmod N\). The coefficient module \(V=\F_2^3\)
uses the natural action on columns. With \(\St\) the integral Steinberg
module of \(\Q^3\), put
\[
 W=(\St\otimes_{\Z} V)_\Gamma,\qquad D=T_{3,1}+T_{3,2},\qquad
 h(t)=t^7+t^5+t^4+t^3+1.
\]
Here \(T_{p,1},T_{p,2}\), for \(p\nmid2N\), are the Hecke operators of
\(\operatorname{diag}(1,1,p)\) and \(\operatorname{diag}(1,p,p)\).
The spherical Hecke operators away from \(2N\) commute
\cite[Theorem 4.7 and its proof, PDF v1]{Shaska}. Trial division by the monic
polynomials of degrees one through three proves that \(h\) is irreducible.
Identify \(k=\F_2[w]/(h(w))\) and put \(U=\ker h(D)\), with \(w\)
acting as \(D\).

\Needspace{8\baselineskip}
\begin{calculation}\label{calc:hecke}
The dimensions of \(W\) and \(U\) over \(\F_2\) are \(170\) and \(7\).
The characteristic polynomial of \(D\) is \(t^{161}(t+1)^2h(t)\).
The indicated Hecke operators act on the \(k\)-line \(U\) by the scalars
\[
\begin{array}{c@{\qquad}ll}
\toprule p&a_p=T_{p,1}|_U&b_p=T_{p,2}|_U\\ \midrule
3 & w^3+w+1 & w^3+1\\
5 & w^2+w+1 & w^6+w^5+w^3+w^2+w+1\\ \bottomrule
\end{array}
\]
\end{calculation}

Here and below \(\Frob_p\) denotes geometric Frobenius.
The simple factor \(h\) in \(\chi_D\) gives \(D|_U\) minimal polynomial
\(h\) by primary decomposition. Thus \(\F_2[D|_U]=k\) and
\(\dim_k U=7/7=1\). Because every
Hecke operator preserves \(U\) and commutes with \(D\), it acts on \(U\)
by a scalar in \(k\). Under any embedding \(k\hookrightarrow\overline\F_2\),
one summand of \(U\otimes_{\F_2}\overline\F_2\) is a common eigenline
for all these operators. The level \(463\) is prime, and \(V\) is the
natural coefficient module allowed in \cite{Shaska}. These facts give
the hypotheses on the level, module and eigenvector in Shaska's
Theorem~4.7.\footnote{We use the numbering of the v1 PDF. Theorem~4.7,
Lemma~2.4 and Proposition~3.3 correspond to Theorem~4.12, Lemma~2.7 and
Proposition~3.4 in the v1 HTML.}
In its proof a Hecke-equivariant quotient from the torsion-free level
\(\Gamma\cap\Gamma(4)\) places the same eigenpacket in the support of
upstairs cohomology. Invoking the attachment theorem gives a
continuous semisimple representation
\[
 \rho\colon G_\Q\longrightarrow\GL_3(\overline\F_2),\quad
 \det(X-\rho(\Frob_p))=X^3+a_pX^2+b_pX+1 \quad(p\nmid926),
\]
unramified outside \(2,463\). This is the arithmetic theorem used in this
paper. Its proof invokes Scholze over the totally real field \(\Q\).
Specifically, Scholze's Theorem~1.0.3 and Corollary~5.4.3
\cite{Scholze} use endoscopic classification in the totally real case.
Shaska's \S1 explains the dependence on \cite[v3, \S0.4]{Ato}
and \cite[v1, Theorems~16.6 and~17.9, \S1.14]{Halleck}.
All assertions below about \(K\) and its point field use this arithmetic
input. The finite calculation of the eigenpacket precedes it.

Continuity and compactness give finite image. By Chebotarev all characteristic
polynomials lie in \(k[X]\), and all determinants are one. Raising matrix
entries to their \(128\)-th powers preserves the characteristic polynomials
of every element. Brauer--Nesbitt for semisimple representations and Lang's
theorem for \(\GL_3\) then give a model over \(k\)
\cite[Lemma 2.4, PDF v1]{Shaska}. Put \(K=\overline{\Q}^{\ker\rho}\).
The same uniqueness argument identifies \(\rho\) up to isomorphism from
all its unramified characteristic polynomials. Changing the embedding of
\(k\) gives a coefficient conjugate with the same kernel.

\subsection{Verification of Calculation \ref{calc:hecke}}
For a projective row \(x\in\PP^2(\F_N)\) choose a unimodular matrix \(Q\)
whose bottom row represents \(x\). Write
\(\langle x,v\rangle=[Q]\otimes Qv\), with \([Q]\) the symbol of its
columns. The signed permutation relation and the addition relation present
\(W\) over \(\F_2\) \cite[Proposition 3.3, PDF v1]{Shaska}. Explicitly, for a
signed permutation matrix \(\sigma\), \(B=I+e_{21}\), and \(C=I+e_{12}\),
\begin{align*}
 \langle x,v\rangle&=\langle x\sigma,\sigma^{-1}v\rangle,\\
 \langle x,v\rangle&=\langle xB,B^{-1}v\rangle+
                         \langle xC,C^{-1}v\rangle .
\end{align*}
The use of \(\Gamma\) or \(\langle\Gamma,-I\rangle\) gives the same
coinvariants since \(-I\) acts trivially here.

Move a distinguished coefficient basis vector to the third position.
Rows with nonzero last entry have representatives \((a,b,1)\) with
\(0\leq a\leq b\leq231\). The other representatives are \((1,r,0)\),
with \(r\) up to sign and inversion, and with \(r=0\) representing the
coordinate axes. This leaves \(27\,145\) signed-permutation orbits.
Applying the addition relation at each projective point to each of the
three coefficient basis vectors gives a binary relation matrix of rank
\(26\,975\).

For \(T_{p,j}\) use the upper triangular row Hermite representatives
\(H\) with quotient \((\Z/p)^j\) listed in \cite[\S3]{Shaska}. The last
row is proportional to \((0,0,1)\bmod N\). Subdivide each symbol
\([HQ]\) into unimodular symbols \([A]\). Each term contributes
\(\langle[\text{bottom row of }A],A^{-1}HQv\rangle\).
For completeness, primitive-normalize the columns of a nonsingular matrix
\(S\). When \(|\det S|>1\), choose a prime \(s\mid\det S\) and a nonzero
vector \(t\in\ker(S\bmod s)\) with centered integral representatives.
Subdivide along \(St/s\). The symbol relation in characteristic two is the
sum of the three symbols obtained by replacing one column by \(St/s\),
discarding dependent triples. Each surviving determinant has absolute value
\(|t_i\det(S)/s|<|\det S|\), which proves termination.

The verifier constructs the four \(170\)-dimensional operators, checks
their mutual commutation, finds rank \(163\) for \(h(D)\), and checks each
scalar in Calculation \ref{calc:hecke} on a basis of its kernel.
A second implementation enumerates signed-permutation orbits directly,
subdivides the Hermite representatives before acting on the source symbols,
and computes the characteristic polynomial by a filtration with cyclic
successive quotients. The ancillary directory contains the scripts and their reference outputs.

\section{The image and the point field}\label{sec:image}
Write an element \(\sum u_iw^i\) of \(k\) as the integer \(\sum u_i2^i\)
in numerical tables. Let \(g_p=\rho(\Frob_p)\). The cubic for \(g_3\)
has no root among the \(128\) elements of \(k\). In its cubic residue field
let \(z\) be the class of \(X\). Its norm is one. Hence \(z^n=1\),
where \(n=7^2\cdot337\). Direct reduction in the basis \(1,z,z^2\) gives
\[
 z^{n/7}=(43,12,82),\qquad z^{n/337}=(50,68,64).
\]
Both differ from \(1\), so \(g_3\) has exact order \(n\). The cubic for
\(g_5\) has three distinct roots with encodings \(8,20,27\). Each is a
nonidentity element of \(k^\times\), a group of prime order \(127\).
Thus \(g_5\) has order \(127\).

For \(q=128\), Hartley's classification
\cite[Theorem 3.7]{ACG} gives the following maximal subgroup types.
The only proper subfield is \(\F_2\), and the extension degree \(7\)
excludes the unitary and index-three cases. The exceptional subgroup
\(A_6\) in case (g) occurs only at \(q=4\).
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Type}&\text{Order}&\text{Prime divisors}\\ \midrule
\text{Point or line stabilizer}&q^3(q+1)(q-1)^2&2,3,43,127\\
\text{Triangle stabilizer}&6(q-1)^2&2,3,127\\
\text{Singer normalizer}&3(q^2+q+1)&3,7,337\\
\text{Subfield group }\PSL_3(\F_2)&168&2,3,7\\ \bottomrule
\end{array}
\]
No row contains both \(337\) and \(127\). Hence \(\operatorname{im}\rho=\SL_3(k)\),
and \(g=|G|=q^3(q^3-1)(q^2-1)=72\,053\,161\,633\,775\,616\).

Take \(E=K^{G_P}\) for a point \(P\) of the projective plane. The point
action is faithful and transitive, so \(E\) has degree \(n\) and Galois
closure \(K\). The element \(g_3\) acts by multiplication by \(z\) on
\(\F_{q^3}\). A power \(z^i\) fixes a \(k\)-line only when
\(z^i\in k^\times\), and a norm-one element of \(k^\times\) has cube one.
Thus \(g_3\) is one \(n\)-cycle. The three eigenlines of \(g_5\) are
its fixed points, and all other orbits have length \(127\). This proves the
splitting assertions of Theorem \ref{thm:main}.

\begin{corollary}
Every polynomial in \(\Q[X]\) with splitting field \(K\) has degree
at least \(16\,513\), and this bound is attained by the minimal polynomial
of any primitive element of \(E\).
\end{corollary}
\begin{proof}
At least one root has a proper stabilizer in \(G\). The largest order of
a proper subgroup in the table is the order of a point stabilizer, so
the orbit of that root has size at least \(n\).
\end{proof}

\section{Coefficients modulo 15}\label{sec:residues}
We specify particular local generators to fix every coefficient modulo
\(15\). For \(p=3\), let
\[
 A(Y)=Y^{49}+Y^{14}+Y+2,\qquad B(Z)=Z^{337}+2Z^3+1 .
\]
Both are irreducible in \(\F_3[X]\). For each of these and the two seeds
over \(\F_5\) below, the ancillary computation checks the Rabin criterion.
For a monic polynomial \(f\) of degree \(d\) it verifies
\(X^{p^d}=X\bmod f\) and
\(\gcd(f,X^{p^{d/s}}-X)=1\) for every prime \(s\mid d\).
Define
\[
 R_3(X)=\prod_{A(\alpha)=0}
 \bigl(X^{337}+2\alpha^{334}X^3+\alpha^{337}\bigr)\in\F_3[X].
\]
Equivalently this is the norm of one factor from \(\F_{3^{49}}\) to \(\F_3\).
Its roots are products \(\alpha\beta\) of roots of \(A\) and \(B\).
If a Frobenius power \(\sigma\) fixes \(\alpha\beta\), then
\(\sigma(\alpha)/\alpha=\beta/\sigma(\beta)\) lies in
\(\F_{3^{49}}\cap\F_{3^{337}}=\F_3\). Its norm from \(\F_{3^{49}}\)
is one, and \(49\) is odd. Thus the ratio is one. Both factors are
fixed, so the orbit length is a multiple of both \(49\) and \(337\).
This proves \(R_3\) is irreducible of degree \(n\).

Over \(\F_5\) use
\[
 C(Z)=Z^{127}+Z^{26}+2,\qquad J(Z)=Z^{127}+4Z^{63}+1.
\]
For \(f=C,J\), let \(\mathcal D(f)\) consist of the monic normalizations
of \((cX+d)^{127}f((aX+b)/(cX+d))\) for
\(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in
\PGL_2(\F_5)\). All members are irreducible of degree \(127\).
Exhausting the \(120\) matrices, up to scalar, gives disjoint sets of
size \(120\) each. Order each set lexicographically on its coefficient
vectors from the constant term upwards, with representatives \(0,\ldots,4\).
Use the first ten elements \(\mathcal D_{10}(J)\) to set
\[
 R_5(X)=X(X-1)(X-2)\!
 \prod_{f\in\mathcal D(C)\,\cup\,\mathcal D_{10}(J)}f(X).
\]
Let \(R\) be the monic degree-\(n\) polynomial modulo \(15\) with
coefficientwise residues \(R_3,R_5\). The ancillary JSON file contains
all its coefficients. For example,
\[
 R=X^{16513}+6X^{16512}+3X^{16511}+9X^{16510}
 +\cdots+2X^3+12X+10\pmod {15}.
\]

\begin{proposition}\label{prop:local}
There is an integral primitive element \(\theta\in E\) whose monic
minimal polynomial reduces to \(R\) modulo \(15\).
\end{proposition}
\begin{proof}
By Theorem \ref{thm:main}, \(\OO_E/3\OO_E\simeq\F_{3^n}\) and
\(\OO_E/5\OO_E\simeq\F_5^3\times(\F_{5^{127}})^{130}\).
In each residue algebra choose an element whose multiplication operator
has characteristic polynomial \(R_p\), using one root of each distinct
irreducible factor in its respective constituent field. The Chinese
remainder theorem gives a common lift in \(\OO_E\). Its characteristic
polynomial on \(E\) reduces to \(R_3\) and \(R_5\). The irreducibility
of the first reduction makes it the minimal polynomial.
\end{proof}

\appendix
\section{A finite expression for an integer lift}\label{sec:integer}
The local residues alone admit many lifts. This appendix fixes one monic
polynomial \(P\in\Z[X]\) by finite arithmetic on its coefficients and the
level-\(463\) Hecke operators. Its splitting field is \(K\). The expression
is an exhaustive reconstruction bound. It has not been numerically evaluated.

\subsection{Bounding the coefficients}
For a number field \(F\) of degree \(d\), write \(d_F\) for its absolute
discriminant. A useful local bound is
\begin{equation}\label{eq:disc}
 v_p(d_F)\le d(1+\lfloor\log_p d\rfloor).
\end{equation}
Indeed, over the maximal unramified subextension at a prime above \(p\),
a uniformizer has Eisenstein minimal polynomial of degree \(e\).
Its derivative generates the different \cite[Chapter III]{Serre}. The
nonzero derivative terms have distinct valuations modulo \(e\), and
the leading term has valuation \(e-1+e v_p(e)\). Summing these upper
bounds with residue-degree weights gives \eqref{eq:disc}. In particular
\(d_E\le(2^{15}463^2)^n<2^{34n}\).

On the archimedean embeddings use the norm
\(\|x\|_\infty=\max_\sigma|\sigma(x)|\). Minkowski's second theorem
\cite{Cassels} bounds the product of the successive minima of \(\OO_E\)
for the unit ball by \((2/\pi)^{r_2}\sqrt{d_E}\). Here the covolume is
\(2^{-r_2}\sqrt{d_E}\), and the unit ball has volume \(2^{r_1}\pi^{r_2}\).
Every minimum is at least one by the field norm. There are consequently
\(n\) linearly independent integers of \(E\), each of norm at most
\(\sqrt{d_E}<2^{17n}\). Subtract integral combinations of \(15\) times
these elements from the lift in Proposition \ref{prop:local}, rounding
its real coordinates in this basis to the nearest multiples of \(15\).
The new lift has norm at most \((15n/2)2^{17n}\).
Its minimal polynomial has coefficients bounded in absolute value by
\((1+(15n/2)2^{17n})^n< H\), where we take
\[
 H=2^{18n^2}.
\]
This rounding step works in the full-rank sublattice generated by the chosen integers.

\subsection{Recognizing the splitting field}
Put \(m=2g\,n!\). For each monic \(f\in\Z[X]\) of degree \(n\)
with \(f\equiv R\bmod15\), set
\[
 T_f=926\,|\disc(f)|,\qquad B_f=T_f^{12577m^2}.
\]
Such \(f\) is irreducible over \(\Q\). For primes \(p\nmid T_f\) define
two numbers in \(\{0,1\}\) by
\begin{align*}
 u_p&=[\,T_{p,1}|_U=T_{p,2}|_U=\id_U\,],\\
 c_p(f)&=[\,X^{\,p^{16384}}=X\text{ in }\F_p[X]/(f)\,].
\end{align*}
Square brackets denote the truth value. Both inputs are finite arithmetic.
Section \ref{sec:hecke} gives the operators for every prime under
consideration, and repeated modular powering gives the second input.
Define the integer
\begin{equation}\label{eq:eps}
 e(f)=\prod_{\substack{p\text{ prime},\ p\le B_f\\p\nmid T_f}}
        \bigl(1-(u_p-c_p(f))^2\bigr).
\end{equation}

\begin{lemma}\label{lem:match}
\(e(f)=1\) if and only if the splitting field of \(f\) in
\(\overline\Q\) equals \(K\).
\end{lemma}
\begin{proof}
In characteristic two an element of \(\GL_3(k)\) has order a power
of two, including one, precisely when its characteristic polynomial is
\((X+1)^3\). Hence \(u_p\) detects this order condition on the image of
Frobenius in \(G\). On the roots of a squarefree reduction of \(f\),
the order of Frobenius is the least common multiple of the factor degrees.
All of them are powers of two precisely when each divides
\(2^{\lfloor\log_2 n\rfloor}=16\,384\). This is exactly \(c_p(f)=1\).
Both conditions are invariant under taking inverses.

Let \(M\) be the splitting field of \(f\), \(L=MK\), and
\(L'=L(\sqrt{\operatorname{rad}(T_f)})\), with \(\operatorname{rad}\)
denoting the product of distinct prime divisors. The radical is even and
squarefree. Every prime dividing \(T_f\) ramifies in this quadratic
extension of \(\Q\), hence in \(L'/\Q\). Conversely, \(L'/\Q\) is
unramified outside those primes. We have \([L':\Q]\le m\).
By \eqref{eq:disc} every discriminant exponent is at most \(m^2\), so \(d_{L'}\le T_f^{m^2}\). Lift any conjugacy class of
\(\Gal(L/\Q)\) to a conjugacy class upstairs. Ahn and Kwon's unconditional
least-prime bound \cite{AK} gives an unramified rational prime at most
\(d_{L'}^{12577}\le B_f\) realizing the chosen class. This prime is
automatically prime to \(T_f\). Consequently \(e(f)=1\) precisely when
the two order conditions agree on every element of \(\Gal(L/\Q)\).

If they agree, the image of \(\Gal(L/M)\) in \(G\) is a normal subgroup
whose elements all have order a power of two. By Cauchy's theorem it is
a \(2\)-group. Simplicity of \(G\) implies that it is trivial, so
\(K\subset M\). Now \(\Gal(M/K)\) is a normal \(2\)-subgroup of the
transitive permutation group on the \(n\) roots of \(f\). Its orbits have
equal size, a power of two dividing the odd integer \(n\). Thus it fixes
every root and \(M=K\). Conversely, if \(M=K\), the matrix representation
and the permutation representation are faithful on the same group, so the
order conditions agree.
\end{proof}

List in lexicographic order on their integer coefficients, starting at
the constant term, the monic degree-\(n\) polynomials \(f_1,\ldots,f_s\)
with coefficients bounded by \(H\) in absolute value and residue \(R\)
modulo \(15\). An explicit finite expression for the promised polynomial is
\begin{equation}\label{eq:poly}
 \boxed{\displaystyle P(X)=\sum_{i=1}^{s} f_i(X)\,e(f_i)
                        \prod_{j<i}\bigl(1-e(f_j)\bigr).}
\end{equation}
The height estimate and Proposition \ref{prop:local} guarantee a surviving
term. Exactly the first survivor contributes. Lemma \ref{lem:match}
identifies its splitting field. Its root field can be fixed by either a point
stabilizer or a line stabilizer. The data actually expanded in this work
are the \(16\,514\) coefficients modulo \(15\).

\section*{Computational material and disclosure}
The ancillary files include a standard-library verifier, a second
implementation using NumPy and SymPy, projective Frobenius cycle types
at the ten odd primes from 3 through 31, and the script
\file{local_polynomial.py} for the reductions in Section \ref{sec:residues}.
The latter computes \(R_3\) as a finite-field norm and \(R_5\) by
multiplication of the indicated factors. The JSON file stores residues
from the constant coefficient upwards. From the \file{anc} directory run
\file{python3 verify_level463.py} for the first calculation and
\file{python3 crosscheck_level463.py} for the second. Run the scripts
with assertions enabled. The second verifier and \file{projective_cycles.py}
use NumPy and SymPy. To regenerate the coefficient list, run
\file{python3 local_polynomial.py check.json} with NumPy and compare
the result with \file{psl3-128-mod15.json}.

OpenAI's ChatGPT (Codex) was used to search for the eigensystem, develop
and run the two implementations, derive the polynomial construction,
search the literature, and draft the text. The two implementations
provide a cross-check of the computation.

\end{document}